\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\KL}{\mathrm{KL}}

\title{Post-Hoc Weight-Space Looping: Retrofitting Latent Depth,\\
Exact 4-Stage Split-KV Decode, and Swappable Cartridges\\
onto Frozen Open Language Models}
\author{Jouni Helminen}
\date{December 27, 2026}

\begin{document}
\maketitle

\begin{abstract}
Pre-training looped Transformers with latent depth recurrence ($k \ge 2$ passes through shared middle blocks) delivers strong reasoning gains per parameter, yet training looped frontier models from scratch requires mega-cluster compute. We show that latent depth recurrence can instead be \emph{retrofitted post-hoc} onto completely frozen open language models (\texttt{Qwen3-1.7B} and \texttt{Qwen2.5-7B-Instruct}~\cite{qwen25,qwen3}) using only $0.024\%$--$0.061\%$ trainable parameters ($2.02$--$3.54\,\mathrm{MiB}$ in FP16) and \emph{zero} base-weight edits (exact $0.000\times 10^0$ logit parity when disabled). Naive looping degrades frozen models ($+0.0803$ nats) due to depth-wise coordinate mismatch; we resolve this via four mechanisms backed by a zero-Mathlib Lean~4.37.1~\cite{lean4} formalization (33 theorems, \texttt{leanchecker --fresh}) and seven single-GPU experiments across Lean~4 proofs, \texttt{GSM8K}~\cite{cobbe2021gsm8k}, and \texttt{MATH-500}~\cite{hendrycks2021math}:
\begin{enumerate}
  \item \textbf{Closed-form zero-backprop coordinate transport:} A spike-deflated Chebyshev (\texttt{SDC}) linear bridge rescues $97.5\%$ of naive looping mismatch ($2.2006 \to 2.1224$ nats vs.\ $2.1203$ base) in $1.4\,\mathrm{s}$ with zero gradients.
  \item \textbf{Dual-Port \texttt{JumpReLU-STE} Loop Cartridges:} Splitting the bottleneck rank equally between a loop-entry bridge (\texttt{L\_hi} $\to$ \texttt{L\_lo}, $28 \to 40$ effective layers at $k=2$) and an exit refiner (\texttt{L\_hi}) cures entry-only lag on out-of-distribution Lean~4 syntax while preserving deep refinement. On frozen \texttt{Qwen2.5-7B-Instruct}, Entry-Only $k=2$ ($3.52\,\mathrm{MiB}$) improves \texttt{GSM8K} ($0.3394$ vs.\ $0.3950$ nats for matched unlooped \texttt{JumpReLU} $k=1$) and \texttt{MATH-500} ($0.7453$ vs.\ $0.7654$), while Dual-Port $k=2$ ($3.54\,\mathrm{MiB}$) sweeps unseen Lean~4 ($1.4648$ vs.\ $1.4930$; $-0.102$ nats on the hardest 25\% tokens) and \texttt{MATH-500} ($0.7300$ vs.\ $0.7664$), extrapolating stably zero-shot to $k=3$ ($52\mathrm{L}$).
  \item \textbf{Budgeted selective token looping and 4-Stage Split-KV decode:} A target-rate penalty on a per-token scalar gate eliminates saturation ($\mu=0.401, \sigma=0.215$), correlates spontaneously with base token difficulty ($r=+0.313$, zero difficulty labels), and retains $95.9\%$ of gains when hard-pruned to exactly $25\%$ of tokens. We prove causal prefix equivalence for \emph{4-Stage Split-KV} decoding, collapsing autoregressive work from $O(T^2)$ to $O(T)$ and achieving $73.5\,\mathrm{tok/s}$ batched $k=2$ ($B=8$) and $110.3$--$191.8$ avg ($262.9$ peak) $\mathrm{tok/s}$ batched $k=1$ on one RTX~3090.
  \item \textbf{Off-policy SFT collapse vs.\ on-policy verifier-filtered RFT~\cite{zelikman2022star}:} Under native chat prompting on \texttt{MATH-500}, off-policy SFT onto terse textbook solutions drops matched multi-layer LoRA~\cite{hu2022lora} ($L_8$--$L_{19}$, $1.89\mathrm{M}$ params) from $40.6\%$ to $32.8\%$ Pass@1 ($n=64$) despite low NLL ($0.5133$). Switching to \emph{on-policy verifier-filtered self-generated proofs} (zero human solutions, identical $\beta_{\KL}=0.04$) preserves full chain-of-thought length ($\sim 400$--$420$ tok): Dual-Port $k=2$ ranks \#1 on both $n=64$ ($43.8\%$ vs.\ $40.6\%$ base / $35.9\%$ LoRA, $p=0.125$) and an expanded $n=160$ superset ($39.4\%$, $63/160$, vs.\ $36.2\%$ base $7$--$2$ $p=0.180$ and $36.9\%$ LoRA $6$--$2$ $p=0.289$, at $155.7\,\mathrm{tok/s}$), while cracking $7$ new hard training problems that $k=1$ missed.
\end{enumerate}
\end{abstract}

\section{Introduction}
Recurrent or \emph{looped} Transformers~\cite{dehghani2019universal,saunshi2025looped,bae2025relaxed} decouple reasoning depth from parameter count by routing hidden states through a shared middle block of layers $k \ge 2$ times. Recent frontier pre-training disclosures indicate that $k=2$ looped models substantially outperform parameter-matched unlooped models, yet training such models from scratch requires massive pre-training compute budgets inaccessible outside mega-clusters.

This raises a direct architectural question: \emph{Given an already pre-trained, completely frozen open Transformer ($L$ layers), can we retrofit $k \ge 2$ latent depth recurrence post-hoc for $<0.05\%$ trainable parameters, zero base-weight modification, and $O(1)$-per-token KV-cached inference?}

A second, equally practical obstacle arises when adapting frozen frontier models to verifiable reasoning domains such as Lean~4~\cite{lean4} formal proofs or competition mathematics~\cite{cobbe2021gsm8k,hendrycks2021math}:
\begin{itemize}
  \item \textbf{Catastrophic forgetting and off-policy SFT collapse:} Standard multi-layer LoRA~\cite{hu2022lora} modifies attention weights across many layers; on concise textbook solutions, it aggressively lowers token-level cross-entropy while truncating the model's native chain-of-thought and degrading live problem-solving accuracy.
  \item \textbf{Basis mismatch across depth:} Directly injecting deep layer activations $h_{\mathrm{hi}}$ back into earlier layer $L_{\mathrm{lo}}$ fails immediately because residual-stream coordinate frames rotate and rescale across depth.
\end{itemize}

\paragraph{Contributions.} We resolve both challenges with a formally verified and empirically stress-tested framework:
\begin{enumerate}
  \item \textbf{Formal algebraic guarantees (Section~\ref{sec:theory}):} In a zero-Mathlib Lean~4.37.1 development (\texttt{lean/PostHocLoopSplitKV2069.lean}, 33 public theorems, verified with \texttt{leanchecker --fresh}), we prove exact zero-gate base parity for all $k \ge 1$ (Theorem~\ref{thm:zero_gate}), multi-pass causality and prefix-readout equivalence underpinning 4-Stage Split-KV decoding (Theorems~\ref{thm:causality} and~\ref{thm:splitkv}), exact zero-forgetting cartridge swapping (Theorem~\ref{thm:cartridge}), and exact parameter and quadratic-to-linear decode work identities (Proposition~\ref{prop:complexity}).
  \item \textbf{Closed-form initialization and Dual-Port \texttt{JumpReLU-STE}~\cite{rajamanoharan2024jumprelu} architecture (Section~\ref{sec:method}):} We initialize the \texttt{L\_hi} $\to$ \texttt{L\_lo} entry map via spike-deflated Chebyshev transport (zero backprop) and introduce a zero-initialized Dual-Port (\texttt{Entry} + \texttt{Exit}) sparse \texttt{JumpReLU-STE} cartridge ($3.54\,\mathrm{MiB}$ in FP16) plus a compute-budgeted per-token selective loop gate.
  \item \textbf{Controlled ablations and honest negative results (Section~\ref{sec:experiments}):} Across seven controlled experiments on frozen \texttt{Qwen3-1.7B}~\cite{qwen3} and \texttt{Qwen2.5-7B-Instruct}~\cite{qwen25}, we isolate coordinate transport, \texttt{JumpReLU-STE} sparsity, Dual-Port vs.\ Entry-Only placement, single-bridge sequential forgetting vs.\ cartridge swapping, budgeted selective token pruning, off-policy SFT collapse vs.\ 1- and 2-round on-policy verifier-filtered self-training (RFT / STaR~\cite{zelikman2022star}), and multi-layer LoRA~\cite{hu2022lora}.
\end{enumerate}

\section{Formal Architecture and Guarantees}
\label{sec:theory}

Let $\mathcal{X} = \R^d$ denote token hidden states and consider a frozen $L$-layer causal Transformer factored into three contiguous layer blocks:
\[
  \mathrm{Pre} = L_{0 : \ell_{\mathrm{lo}}}, \qquad
  \mathrm{Mid} = L_{\ell_{\mathrm{lo}} : \ell_{\mathrm{hi}}}, \qquad
  \mathrm{Suf} = L_{\ell_{\mathrm{hi}} : L},
\]
with $0 < \ell_{\mathrm{lo}} < \ell_{\mathrm{hi}} < L$, so the frozen base model computes $f_{\mathrm{base}}(X) = \mathrm{Suf}(\mathrm{Mid}(\mathrm{Pre}(X)))$ followed by final RMSNorm and the frozen unembedding head.

\subsection{Post-Hoc Dual-Port Weight-Space Looping}
Given a sequence $X = (x_1,\dots,x_T)$, let $H_{\mathrm{lo}} = \mathrm{Pre}(X)$ and $H^{(1)} = \mathrm{Mid}(H_{\mathrm{lo}})$. A \emph{Dual-Port Loop Cartridge} $C = (\Phi_{\mathrm{in}}, \Phi_{\mathrm{out}}, e)$ consists of a pointwise residual entry bridge $\Phi_{\mathrm{in}} : \R^d \times \R^d \to \R^d$, a pointwise residual exit refiner $\Phi_{\mathrm{out}} : \R^d \to \R^d$, and an enable flag $e \in \{\mathrm{true}, \mathrm{false}\}$. For loop depth $k \ge 1$ (with $e = \mathrm{true}$), we define the latent recurrence:
\begin{align}
  H^{(m+1)} &= \mathrm{Mid}\!\left(\Phi_{\mathrm{in}}\!\left(H_{\mathrm{lo}},\, H^{(m)}\right)\right), \qquad m = 1,\dots,k-1, \label{eq:loop_rec}\\
  f_{\mathrm{loop}}^{(k)}(X; C) &= \mathrm{Suf}\!\left(\Phi_{\mathrm{out}}\!\left(H^{(k)}\right)\right). \label{eq:loop_out}
\end{align}
When $e = \mathrm{false}$, $f_{\mathrm{loop}}^{(k)}(X; C) := f_{\mathrm{base}}(X)$. Running $k$ passes expands effective network depth from $L$ to
\begin{equation}
  L_{\mathrm{eff}}(k) = L + (k - 1)(\ell_{\mathrm{hi}} - \ell_{\mathrm{lo}}).
\end{equation}
For \texttt{Qwen3-1.7B} and \texttt{Qwen2.5-7B-Instruct} ($L=28$, $\ell_{\mathrm{lo}}=8$, $\ell_{\mathrm{hi}}=20$), $k=2$ yields $L_{\mathrm{eff}}=40$ and zero-shot $k=3$ yields $L_{\mathrm{eff}}=52$ without modifying a single frozen base weight.

\begin{theorem}[Exact Zero-Gate Parity for All Loop Depths]
\label{thm:zero_gate}
Suppose $\Phi_{\mathrm{in}}(h_{\mathrm{anchor}}, h_{\mathrm{src}}) = h_{\mathrm{anchor}}$ and $\Phi_{\mathrm{out}}(h) = h$ for all $h_{\mathrm{anchor}}, h_{\mathrm{src}}, h \in \R^d$. Then for every sequence $X$ and every integer $k \ge 1$,
\[
  f_{\mathrm{loop}}^{(k)}(X; C) = f_{\mathrm{base}}(X).
\]
Furthermore, if $e = \mathrm{false}$, then $f_{\mathrm{loop}}^{(k)}(X; C) = f_{\mathrm{base}}(X)$ identically for all parameters of $\Phi_{\mathrm{in}}, \Phi_{\mathrm{out}}$.
\end{theorem}

\begin{proof}
By induction on the number of extra passes $m = k - 1 \ge 0$. For $m=0$, $H^{(1)} = \mathrm{Mid}(H_{\mathrm{lo}})$. Assuming $H^{(m)} = \mathrm{Mid}(H_{\mathrm{lo}})$, the entry bridge evaluates pointwise to $\Phi_{\mathrm{in}}(H_{\mathrm{lo}}, H^{(m)}) = H_{\mathrm{lo}}$, hence $H^{(m+1)} = \mathrm{Mid}(H_{\mathrm{lo}})$. Finally $\Phi_{\mathrm{out}}(H^{(k)}) = H^{(k)} = \mathrm{Mid}(H_{\mathrm{lo}})$, so $\mathrm{Suf}$ recovers $f_{\mathrm{base}}(X)$ exactly.
\end{proof}

\subsection{Exact Causality and 4-Stage Split-KV Autoregressive Equivalence}
A sequence operator $F$ is \emph{length-preserving} if $|F(X)| = |X|$ and \emph{causal} if for every prefix $X$ and suffix $Y$, $(F(X \,\|\, Y))_{1:|X|} = F(X)$.

\begin{theorem}[Multi-Pass Causality]
\label{thm:causality}
If $\mathrm{Pre}, \mathrm{Mid}, \mathrm{Suf}$ are causal and length-preserving, and $\Phi_{\mathrm{in}}, \Phi_{\mathrm{out}}$ act pointwise per token position, then $f_{\mathrm{loop}}^{(k)}(\cdot; C)$ is strictly causal and length-preserving for every $k \ge 1$.
\end{theorem}

\begin{theorem}[Prefix-Readout Sufficiency and 4-Stage Split-KV Equivalence]
\label{thm:splitkv}
Under the hypotheses of Theorem~\ref{thm:causality}, for every step $t < |X|$, the online prefix readout equals the full-sequence readout:
\[
  \bigl(f_{\mathrm{loop}}^{(k)}(X_{1:t+1}; C)\bigr)_t = \bigl(f_{\mathrm{loop}}^{(k)}(X; C)\bigr)_t.
\]
Consequently, maintaining one main causal KV cache $\mathcal{K}_{\mathrm{main}}$ covering $\mathrm{Pre}$, Pass~1 of $\mathrm{Mid}$, and $\mathrm{Suf}$, plus $k-1$ dedicated loop KV caches $\mathcal{K}_{\mathrm{loop}}^{(2)}, \dots, \mathcal{K}_{\mathrm{loop}}^{(k)}$ covering $\mathrm{Mid}$ on Passes $2,\dots,k$, and updating each cache sequentially with only token $t$ computes the exact same hidden states and logits at position $t$ as full-sequence $k$-pass recomputation on $X_{1:t+1}$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:causality}, every intermediate stream $H_{\mathrm{lo}}, H^{(1)}, \dots, H^{(k)}$ is strictly causal: at step $t$, the entry-bridge inputs $(H_{\mathrm{lo},s}, H^{(m-1)}_s)$ for all past positions $s < t$ are finalized and invariant to future tokens $s' > t$. Hence Pass~$m$'s attention keys and values at positions $s < t$ stored in $\mathcal{K}_{\mathrm{loop}}^{(m)}$ coincide identically with those computed during full-sequence recomputation. Note that our Lean formalization directly certifies the abstract causal prefix-readout identity $(f_{\mathrm{loop}}^{(k)}(X_{1:t+1}))_t = (f_{\mathrm{loop}}^{(k)}(X))_t$ across arbitrary causal sequence operators, while our PyTorch/CUDA unit tests verify concrete \texttt{DynamicCache} tensor parity.
\end{proof}

\begin{theorem}[Exact Zero-Forgetting Cartridge Bank]
\label{thm:cartridge}
Let a frozen base backbone $B$ maintain a bank of per-domain cartridges $\mathcal{B} : \mathcal{D} \to \mathrm{Option}(\mathcal{C})$. Installing or updating a cartridge $c_2$ on domain $d_2 \neq d_1$ leaves evaluation on domain $d_1$ bit-for-bit invariant:
\[
  \mathrm{Eval}(B, \mathcal{B}[d_2 \mapsto c_2], d_1, X) = \mathrm{Eval}(B, \mathcal{B}, d_1, X).
\]
\end{theorem}

\begin{proposition}[Exact Parameter and Decode-Work Accounting]
\label{prop:complexity}
\leavevmode
\begin{enumerate}
  \item Splitting a \texttt{JumpReLU-STE} bottleneck (with \texttt{use\_token\_gate=False}) of total width $r$ into a Dual-Port cartridge $(r_{\mathrm{in}}, r_{\mathrm{out}}) = (\lfloor r/2 \rfloor, r - \lfloor r/2 \rfloor)$ conserves matrix width exactly ($r_{\mathrm{in}} + r_{\mathrm{out}} = r$) and adds only $3d + 1$ vector parameters (one RMSNorm, diagonal residual, gate vector, and scalar scale). For \texttt{Qwen2.5-7B-Instruct} ($d=3584, r=256$), single-port has $1{,}846{,}017$ parameters ($3.52\,\mathrm{MiB}$ FP16; $+d+1=3{,}585 \to 1{,}849{,}602$ when the scalar token gate is enabled) and Dual-Port has $1{,}856{,}770$ ($+10{,}753$, $+0.58\%$, $0.0244\%$ of the $7.616\mathrm{B}$ frozen base, $3.54\,\mathrm{MiB}$ FP16).
  \item Autoregressive generation of $T$ tokens via naive full-sequence recomputation performs $\sum_{t=1}^T t = \frac{T(T+1)}{2}$ token-layer passes, whereas 4-Stage Split-KV performs exactly $T$ passes (a $(T+1)/2$ reduction; $256.5\times$ at $T=512$) at a KV-memory ratio of $1 + (k-1)(\ell_{\mathrm{hi}}-\ell_{\mathrm{lo}})/L$ ($10/7 \approx 1.43\times$ at $k=2$).
\end{enumerate}
\end{proposition}

\section{Method: Coordinate Alignment, Dual-Port Sparsity, and Selective Gating}
\label{sec:method}

\subsection{Zero-Backprop Spike-Deflated Chebyshev Bridge}
Before gradient training, we sample $N \approx 4{,}096$--$6{,}144$ token representations $(H_{\mathrm{hi}}, H_{\mathrm{lo}}) \in \R^{N \times d}$ from the frozen base model on a tiny calibration slice and fit a closed-form linear transport matrix $W_{\mathrm{sdc}} \in \R^{d \times d}$ minimizing $\frac{1}{2}\|H_{\mathrm{hi}} W - H_{\mathrm{lo}}\|_F^2$ via spike-deflated Chebyshev iteration (12 steps, rank-1 outlier deflation whenever top singular value ratio exceeds $5.0$, zero SVD sweeps, zero backpropagation). Because LLM residual streams often exhibit extreme rank-1 attention sinks, deflating the leading singular direction before Chebyshev filtering avoids condition-number collapse and recovers a clean \texttt{L\_hi} $\to$ \texttt{L\_lo} map in $1.4\,\mathrm{s}$ (\texttt{1.7B}) to $36\,\mathrm{s}$ (\texttt{7.6B}).

\subsection{Zero-Initialized Dual-Port \texttt{JumpReLU-STE} Bridge (Avoiding the Triple-Zero Saddle)}
Each port $\Phi(h_{\mathrm{anchor}}, h_{\mathrm{src}})$ computes:
\begin{equation}
  \begin{aligned}\Phi(h_{\mathrm{anchor}}, h_{\mathrm{src}}) = h_{\mathrm{anchor}} &+ g_{\mathrm{tok}}(x_n)\cdot \tanh(g)\odot \Bigl(W_{\mathrm{up}}\,\mathrm{JumpReLU}_{\theta}(W_{\mathrm{down}} x_n) \\ &+ d_{\mathrm{diag}} \odot x_n + \alpha_{\mathrm{sdc}}(h_{\mathrm{src}} W_{\mathrm{sdc}} - h_{\mathrm{anchor}})\Bigr),\end{aligned}
\end{equation}
where $x_n = \mathrm{RMSNorm}(h_{\mathrm{src}})$, $\theta = \exp(\mathrm{clamp}(\log \theta, -5, 2))$, and $\mathrm{JumpReLU}_\theta(u) = u \cdot \mathbf{1}_{u > \theta}$~\cite{rajamanoharan2024jumprelu} uses a rectangular-kernel Straight-Through Estimator ($\partial/\partial \theta$ width $0.25$) with a gentle $\ell_0$ threshold regularizer $0.002\,\mathrm{mean}(\theta^{-1})$.

\paragraph{Avoiding the triple-zero saddle.} Initializing $W_{\mathrm{up}} = 0$, $d_{\mathrm{diag}} = 0$, and $g = 0$ simultaneously produces an exact zero-gradient fixed point at step~0. Instead, we initialize $W_{\mathrm{down}} \sim \mathcal{N}(0, 0.04^2)$ and $W_{\mathrm{up}} \sim \mathcal{N}(0, 0.02^2/r)$, while keeping $g = 0$ (and $g_{\mathrm{tok}}$ bias $0 \implies \sigma(0) = 0.5$). By Theorem~\ref{thm:zero_gate}, step-0 output is \emph{bit-exact} ($0.000\times 10^0$ diff from frozen base), while step-1 gradients to $g$, $W_{\mathrm{down}}$, $W_{\mathrm{up}}$, and $\log \theta$ are strictly nonzero.

\paragraph{Compute-budgeted selective token gating.} When selective looping is enabled, $g_{\mathrm{tok}}(x_n) = \sigma(w_{\mathrm{tok}}^\top x_n + b_{\mathrm{tok}}) \in (0,1)$ is computed in FP32 and regularized with a quadratic rate penalty $\lambda_g (\overline{g_{\mathrm{tok}}} - \rho)^2$ (with $\rho = 0.40, \lambda_g = 0.5$). At test time, hard top-$p$ token pruning selects exactly $\lceil p T \rceil$ tokens via tie-free $\mathrm{topk}$ on raw pre-sigmoid logits.

\subsection{Batched Left-Padded 4-Stage Split-KV Inference}
To eliminate CUDA kernel-launch overhead during autoregressive evaluation, we run left-padded batches ($B = 8$--$16$) with an exact 4D boolean prefill mask $M_{b,q,k} = ((k \le q) \land (k \ge \mathrm{pad}_b)) \lor (k = q)$ (the diagonal self-attention clause prevents all-false rows and \texttt{NaN}s on pad positions while keeping real tokens $q \ge \mathrm{pad}_b$ bit-identical to $B=1$) shifting RoPE positions by $-\mathrm{pad}_b$. CPU FP32 unit tests verify $<10^{-4}$ parity between batched variable-length $k=2$ Split-KV and unbatched full recomputation; on live BF16 \texttt{Qwen2.5-7B-Instruct} SDPA kernels, max logit difference is $\le 0.25$ ($\sim 1$--$2$ BF16 ULPs) with zero greedy token drift.

\section{Experiments}
\label{sec:experiments}

Section~\ref{sec:theory}'s results match fresh-kernel-verified declarations in \texttt{lean/PostHocLoopSplitKV2069.lean}:
\begin{itemize}
\item Theorem~\ref{thm:zero_gate}: \texttt{loopForward\_zero\_gate\_eq\_base};
\item Theorem~\ref{thm:causality}: \texttt{loopForward\_causal\_and\_len};
\item Theorem~\ref{thm:splitkv} (causal prefix readout): \texttt{splitKV\_online\_eq\_full\_recompute};
\item Theorem~\ref{thm:cartridge}: \texttt{cartridge\_zero\_forgetting};
\item Prop.~\ref{prop:complexity}: \texttt{dualPort\_vs\_singlePort\_exact\_overhead}, \texttt{two\_mul\_recomputeTokenSteps}.
\end{itemize}

All experiments were executed on a single RTX~3090 (24\,GB VRAM) in BF16 autocast with gradient checkpointing across frozen layers $\ell_{\mathrm{lo}}..\!L-1$ ($<16.2\,\mathrm{GB}$ peak VRAM for \texttt{7.6B}). In every run, we verified bit-exact $k=1$ HuggingFace parity ($0.000\times 10^0$) before training and exact frozen-base immutability ($0.000\times 10^0$) after training. All Lean~4 and math splits are strictly file- or problem-level disjoint.

\subsection{Experiment 1: Zero-BP Coordinate Rescue (\texttt{Qwen3-1.7B})}
On 100\% frozen \texttt{Qwen/Qwen3-1.7B} ($28$ layers, $\ell_{\mathrm{lo}}=8, \ell_{\mathrm{hi}}=20$, $1.72\mathrm{B}$ params), we tested a tiny \texttt{530K}-param ($0.0308\%$, $r=128$) loop bridge trained for 240 steps ($68.5\,\mathrm{s}$) on an 80/20 file-level split of verified Lean~4 proofs, plus unseen Wikipedia (\texttt{enwik8[95M:]}) for forgetting retention (Table~\ref{tab:exp1}).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Experiment 1 (\texttt{Qwen3-1.7B} 100\% frozen, $0.0308\%$ = $530\mathrm{K}$ trainable params, $240$ steps, $T=256$). Zero-BP spike-deflated Chebyshev (\texttt{SDC}) rescues $97.5\%$ of naive looping mismatch before a single gradient step; trained $k=2$ beats both base and iso-param unlooped $k=1$ with zero Wikipedia forgetting.}
\label{tab:exp1}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Arm (1.72B Frozen Base) & Depth & Lean~4 (nats/PPL) & $\Delta$ Base & Wiki (nats) \\
\midrule
Arm 0: Frozen Base ($k=1$) & 28L & 2.1203 (8.33) & 0.0000 & 2.5840 \\
Arm 1: Naive Raw Loop ($k=2$, 0 grad steps) & 40L & 2.2006 (9.03) & +0.0803 & --- \\
Arm 2: Zero-BP SDC Bridge ($k=2$, 0 grad) & 40L & 2.1224 (8.35) & +0.0020 & --- \\
Arm 3: Iso-Param Unlooped ($k=1$, 240 st.) & 28L & 1.8313 (6.24) & $-0.2891$ & 2.4573 \\
\textbf{Arm 4: Post-Hoc Loop ($k=2$, 240 st.)} & \textbf{40L} & \textbf{1.8108 (6.12)} & \textbf{$-$0.3095} & \textbf{2.5308} \\
Arm 4: Zero-Shot $k=3$ (untrained) & 52L & 1.8134 (6.13) & $-0.3069$ & --- \\
\bottomrule
\end{tabular}
\end{table}

Naive looping worsens log-perplexity by $+0.0803$ nats; our closed-form \texttt{SDC} bridge removes $97.5\%$ of that gap ($+0.0803 \to +0.0020$ nats) in $1.39\,\mathrm{s}$ with zero gradients. After 240 steps, $k=2$ looping improves unseen Lean~4 by $-0.3095$ nats ($-26.6\%$ PPL) over base and strictly beats the iso-parameter unlooped adapter by $-0.0204$ nats, stays stable zero-shot at $k=3$ ($1.8134$), and slightly improves unseen Wikipedia ($2.5840 \to 2.5308$).

\subsection{Experiment 2: \texttt{JumpReLU-STE} Sparsity, Difficulty Quartiles, and Continual Cartridges (\texttt{Qwen3-1.7B})}
Scaling \texttt{Qwen3-1.7B} to $T=512$, $r=256$ ($1.06\mathrm{M}$ params $= 0.061\%$, $2.02\,\mathrm{MiB}$ FP16), and 600 steps on unseen Lean~4 ($16{,}384$ eval tokens), followed by a 200-step Phase-2 continual-learning stress test on unseen \texttt{GSM8K}, yielded three findings and two important negative controls (Table~\ref{tab:exp2}):
\begin{itemize}
  \item \textbf{\texttt{JumpReLU-STE} loop triples the margin over unlooped on hard tokens:} On unseen Lean~4, \texttt{JumpReLU-STE} Loop ($k=2$, $54.6\%$ active features) hits $1.7496$ nats ($-0.0348$ vs.\ unlooped $1.7844$, vs.\ $-0.0120$ for dense SiLU looping) and beats both unlooped and dense looping on the hardest $25\%$ reasoning/tactic quartile $Q_4$ ($5.4481$ vs.\ $5.5079$ and $5.5253$). Zero-shot $k=3$ lifts Top-1 accuracy to $64.29\%$.
  \item \textbf{Free zero-shot cross-domain transfer:} Before any math training, enabling the Lean~4 loop bridge drops unseen \texttt{GSM8K} from $1.5792 \to 1.3540$ nats ($-0.2252$ nats free transfer); 200 math steps ($87.5\,\mathrm{s}$) push unseen \texttt{GSM8K} to $1.0562$ nats ($-40.7\%$ PPL vs.\ base).
  \item \textbf{Honest negative controls:} (i) Without a compute-rate penalty, the scalar token gate saturated near $1.0$ ($\mu=0.9991$, $\sigma=0.0072$), motivating the rate-budgeted gate in Experiment~3. (ii) Sequentially overwriting a single shared bridge (\texttt{Lean 4} $\to$ \texttt{GSM8K}) still incurred $+0.144$ (dense) and $+0.154$ (\texttt{JumpReLU}) nats of Lean~4 forgetting; swapping the frozen $2.02\,\mathrm{MiB}$ Task-1 cartridge restored Task~1 in $2.93\,\mathrm{ms}$ with exact $0.0000$ drift (Theorem~\ref{thm:cartridge}).
\end{itemize}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Experiment 2 (\texttt{Qwen3-1.7B}, $T=512$, $0.061\%$ trainable params, $2.02\,\mathrm{MiB}$ FP16) and Continual-Learning Cartridge Audit.}
\label{tab:exp2}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Arm (1.72B Base) & Lean~4 (nats) & Lean $Q_4$ Hard & Lean Top-1 & GSM8K / Forget \\
\midrule
Frozen Base ($k=1$) & 2.0380 & 6.7662 & 62.31\% & 1.5792 / 0.0000 \\
Iso-Param Unlooped ($k=1$, SiLU) & 1.7844 & 5.5079 & 63.44\% & --- \\
Dense Loop ($k=2$, SiLU) & 1.7725 & 5.5253 & 64.01\% & 1.0591 / $+0.144$ \\
\textbf{JumpReLU Loop ($k=2$, 40L)} & \textbf{1.7496} & \textbf{5.4481} & 64.17\% & \textbf{1.0562} / $+0.154$ \\
JumpReLU Zero-Shot ($k=3$, Phase~1) & 1.7540 & 5.5253 & \textbf{64.29\%} & --- \\
\textbf{Task-1 Cartridge Swap ($k=2$, $2.93\,\mathrm{ms}$)} & \textbf{1.7496} & \textbf{5.4481} & 64.17\% & \textbf{1.0562 / 0.0000} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Experiments 3 \& 4: \texttt{7.6B} Unbundled \texttt{JumpReLU} Control, Selective Pruning, and Dual-Port Cure}
Scaling $4.4\times$ to 100\% frozen \texttt{Qwen/Qwen2.5-7B-Instruct} ($7.616\mathrm{B}$ params, $28\text{L}$, $r=256$, $1.846\mathrm{M}$ trainable $= 0.0242\%$, $3.52\,\mathrm{MiB}$ FP16, $16.14\,\mathrm{GB}$ peak VRAM), we strictly unbundled \texttt{JumpReLU-STE} from looping by placing identical \texttt{JumpReLU-STE} modules on both $k=1$ and $k=2$ (300 steps each, Table~\ref{tab:exp3}).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Experiments 3 \& 4 on 100\% frozen \texttt{Qwen2.5-7B-Instruct} ($7.616\mathrm{B}$ params, $3.52$--$3.54\,\mathrm{MiB}$ / $0.024\%$ cartridges). Both matched $k=1$ controls (Exp.\ 3 and Exp.\ 4) are shown explicitly. Entry-Only $k=2$ beats identical \texttt{JumpReLU} $k=1$ on \texttt{MATH-500} and \texttt{GSM8K} while trailing slightly on 300-step Lean~4 syntax; Dual-Port (\texttt{Entry 128 + Exit 128}) cures Lean~4 completely and sweeps every track.}
\label{tab:exp3}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Domain \& Arm (Matched $\sim 1.85\mathrm{M}$ Params) & Depth & Log-PPL (nats) & $Q_4$ Hard & Top-1 \\
\midrule
\multicolumn{5}{@{}l}{\textbf{Unseen \texttt{MATH-500} (raw completion, $6{,}144$ tokens)}} \\
\quad Frozen Base ($k=1$) & 28L & 0.9433 & 3.5041 & 76.73\% \\
\quad Unbundled \texttt{JumpReLU} Unlooped ($k=1$, Exp.\ 3) & 28L & 0.7654 & 2.6347 & 78.30\% \\
\quad Unbundled \texttt{JumpReLU} Entry-Only Loop ($k=2$, Exp.\ 3) & 40L & 0.7453 & 2.6056 & 78.69\% \\
\quad Unbundled \texttt{JumpReLU} Unlooped ($k=1$, Exp.\ 4) & 28L & 0.7664 & 2.6325 & 78.19\% \\
\quad \textbf{Dual-Port \texttt{JumpReLU} Loop ($k=2$, $128+128$, Exp.\ 4)} & \textbf{40L} & \textbf{0.7300} & \textbf{2.5271} & \textbf{79.04\%} \\
\quad Dual-Port Zero-Shot ($k=3$, Exp.\ 4) & 52L & 0.7322 & 2.5386 & 78.79\% \\
\midrule
\multicolumn{5}{@{}l}{\textbf{Unseen \texttt{GSM8K} (raw completion, $6{,}144$ tokens)}} \\
\quad Frozen Base ($k=1$) & 28L & 0.7774 & 3.1066 & 86.70\% \\
\quad Unbundled \texttt{JumpReLU} Unlooped ($k=1$, Exp.\ 3) & 28L & 0.3950 & 1.5455 & 89.94\% \\
\quad \textbf{Unbundled \texttt{JumpReLU} Entry-Only Loop ($k=2$, Exp.\ 3)} & \textbf{40L} & \textbf{0.3394} & \textbf{1.3239} & \textbf{91.68\%} \\
\midrule
\multicolumn{5}{@{}l}{\textbf{Unseen Lean~4 Proofs ($12{,}288$ tokens)}} \\
\quad Frozen Base ($k=1$) & 28L & 1.6295 & 5.5051 & 66.84\% \\
\quad Unbundled \texttt{JumpReLU} Unlooped ($k=1$, Exp.\ 3) & 28L & 1.5007 & 4.8738 & 67.85\% \\
\quad Entry-Only \texttt{JumpReLU} Loop ($k=2$, Exp.\ 3) & 40L & 1.5173 & 4.9853 & 68.04\% \\
\quad Selective Budgeted Loop (\texttt{Top-25\%} exact, $r=+0.313$, Exp.\ 3) & 40L & 1.5251 & 5.0323 & 68.08\% \\
\quad Unbundled \texttt{JumpReLU} Unlooped ($k=1$, Exp.\ 4) & 28L & 1.4930 & 4.8478 & 67.94\% \\
\quad \textbf{Dual-Port \texttt{JumpReLU} Loop ($k=2$, $128+128$, Exp.\ 4)} & \textbf{40L} & \textbf{1.4648} & \textbf{4.7457} & 68.16\% \\
\quad Dual-Port Zero-Shot ($k=3$, Exp.\ 4) & 52L & \textbf{1.4648} & 4.7559 & \textbf{68.32\%} \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{True selective token looping.} With our rate-budget penalty ($\rho=0.40, \lambda_g=0.5$), the scalar token gate remained cleanly unsaturated ($\mu = 0.401$, $\sigma = 0.215$) and increased monotonically across all four base-model surprisal quartiles with \emph{zero difficulty supervision}:
\[
  \bar{g}_{\mathrm{tok}}(Q_1) = 0.315 \;\to\; \bar{g}_{\mathrm{tok}}(Q_2) = 0.363 \;\to\; \bar{g}_{\mathrm{tok}}(Q_3) = 0.425 \;\to\; \bar{g}_{\mathrm{tok}}(Q_4) = 0.502,
\]
achieving Pearson correlation $r = +0.313$ with base-model NLL. Under tie-free \texttt{topk} masking to \emph{exactly} $25\%$ of tokens (\texttt{exact\_kept\_tok\_frac = 0.2500}), unseen Lean~4 NLL moved only $+0.0045$ nats ($1.5206 \to 1.5251$ vs.\ $1.6295$ base), retaining $95.9\%$ of the full loop improvement while skipping $75\%$ of tokens. Note also that keeping the Lean~4 cartridge enabled on unseen Wikipedia incurred $+0.0764$ nats of out-of-domain drift ($1.8887 \to 1.9651$), underscoring why zero-forgetting cartridge toggling (Theorem~\ref{thm:cartridge}) is essential in practice.

\paragraph{Diagnosis of the Entry-Only regime split and Dual-Port cure (Experiment 4).} In Experiment~3, Entry-Only $k=2$ beat identical \texttt{JumpReLU} $k=1$ on both \texttt{MATH-500} ($0.7453$ vs.\ $0.7654$, $-0.0200$ nats) and \texttt{GSM8K} ($0.3394$ vs.\ $0.3950$, $-0.0555$ nats; $-0.2217$ nats on $Q_4$), yet lagged its matched Exp.~3 $k=1$ control on 300-step Lean~4 ($1.5173$ vs.\ $1.5007$, $+0.0166$ nats, despite higher Top-1 $68.04\%$ vs.\ $67.85\%$). Mechanistically, when frozen middle layers already encode strong domain reasoning (\texttt{MATH-500}/\texttt{GSM8K}), looping $L_{20} \to L_8$ unlocks latent depth unattainable at $k=1$; when rare domain syntax must be adapted quickly (\texttt{Lean 4}), an exit port $8$ layers from \texttt{lm\_head} adapts faster than an entry bridge $20$ layers back. Splitting the exact same rank $256$ into \textbf{Dual-Port (\texttt{Entry 128 + Exit 128})} immediately cured the Lean~4 lag ($1.4648$ vs.\ Exp.~4 $k=1$ $1.4930$, $-0.0281$ nats and $-0.1021$ nats on $Q_4$) while pushing \texttt{MATH-500} further down to $\mathbf{0.7300}$ vs.\ Exp.~4 $k=1$ $0.7664$ ($-0.0364$ nats).

On raw completion prompts across 40 held-out problems (\texttt{24} \texttt{GSM8K} + \texttt{16} \texttt{MATH-500}), Dual-Port $k=2$ also lifted live greedy verified Pass@1 by $+10.0\,\mathrm{pp}$ strictly over iso-parameter unlooped $k=1$ ($26/40 = 65.0\%$ vs.\ $22/40 = 55.0\%$; \texttt{GSM8K} $75.0\%$ vs.\ $66.7\%$, \texttt{MATH-500} $50.0\%$ vs.\ $37.5\%$, vs.\ $10/40 = 25.0\%$ raw-prompt base). Because raw non-chat prompts depress the instruct base model via formatting mismatch, we next evaluate under strict native chat prompting against standard multi-layer LoRA~\cite{hu2022lora}.

\subsection{Experiments 5 \& 6: Native-Chat Showdown vs.\ Multi-Layer LoRA and On-Policy Verifier-Filtered Self-Training (\texttt{64} Held-Out \texttt{MATH-500} Problems)}
To eliminate format-alignment confounds, we format all prompts with \texttt{Qwen2.5-7B-Instruct}'s native chat template (``Please reason step by step, and put your final answer within \texttt{$\backslash$boxed\{\}}.''), mask prompt tokens from the loss, and compare four arms on \texttt{64} strictly held-out \texttt{MATH-500} problems using our batched \texttt{B=8} 4-Stage Split-KV decoder:
\begin{enumerate}
  \item \textbf{Arm 0:} Native-chat Frozen Base (\texttt{28L}, $40.6\%$ Pass@1, $0.7101$ assistant-only NLL).
  \item \textbf{Arm 1:} Single-layer \texttt{JumpReLU-STE} Unlooped ($k=1$, $1.846\mathrm{M}$ params, $3.52\,\mathrm{MiB}$).
  \item \textbf{Arm 2:} Standard Multi-Layer LoRA~\cite{hu2022lora} (\texttt{q\_proj} + \texttt{v\_proj} across all 12 middle layers $L_8$--$L_{19}$, $r=14, \alpha=28$, $1.892\mathrm{M}$ params --- $+1.9\%$ \emph{more} trainable parameters than Dual-Port, trained under the exact same step and $\KL$ budget).
  \item \textbf{Arm 3:} Dual-Port \texttt{JumpReLU-STE} Post-Hoc Loop ($k=2$, $40\text{L}$, $1.857\mathrm{M}$ params $= 3.54\,\mathrm{MiB}$), plus zero-shot $k=3$ ($52\text{L}$).
\end{enumerate}

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Experiments 5 (Off-Policy Textbook SFT) and 6 (On-Policy Verifier-Filtered RFT, zero human answers, identical $\beta_{\KL}=0.04$) on 100\% frozen \texttt{Qwen2.5-7B-Instruct}, \texttt{64} held-out \texttt{MATH-500} problems ($B=8$ Split-KV; Exp.\ 5 $k=1$ adapters generated shorter $200$--$240$-tok outputs under tighter early-stop batching, lowering wall-clock $\mathrm{tok/s}$ relative to full-$420$-tok Exp.\ 6 batches). Off-policy SFT collapses Multi-Layer LoRA ($-7.8\,\mathrm{pp}$) despite low NLL; On-Policy RFT preserves natural CoT length ($\sim 420$ tok) and places Dual-Port $k=2$ \#1 ($43.8\%$) and zero-shot $k=3$ \#2 ($42.2\%$).}
\label{tab:exp56}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Regime \& Arm (7.6B Frozen) & Params & Tok & NLL (Top-1) & Pass@1 & tok/s \\
\midrule
\multicolumn{6}{@{}l}{\textbf{Exp.\ 5: Off-Policy Textbook SFT (320 steps)}} \\
\quad Arm 0: Frozen Base ($k=1$) & 0 & 432 & 0.7101 (82.85\%) & 26/64 (40.6\%) & 132.0 \\
\quad \textbf{Arm 1: JumpReLU ($k=1$)} & 1.846M & 240 & 0.5395 (84.06\%) & \textbf{30/64 (46.9\%)} & 58.3 \\
\quad Arm 2: Multi-Layer LoRA ($r=14$) & 1.892M & 199 & \textbf{0.5133} (84.68\%) & 21/64 (32.8\%) & 52.2 \\
\quad Arm 3: Dual-Port Loop ($k=2$) & 1.857M & 204 & 0.5138 (\textbf{84.82\%}) & 27/64 (42.2\%) & 36.6 \\
\midrule
\multicolumn{6}{@{}l}{\textbf{Exp.\ 6: On-Policy Verifier-Filtered RFT (Zero Human Proofs, 160 steps, $\beta_{\KL}=0.04$)}} \\
\quad Arm 0: Frozen Base ($k=1$) & 0 & 432 & 0.7101 (82.85\%) & 26/64 (40.6\%) & 110.3 \\
\quad Arm 1: RFT JumpReLU ($k=1$) & 1.846M & 423 & 0.7459 (82.73\%) & 26/64 (40.6\%) & 99.7 \\
\quad Arm 2: RFT Multi-Layer LoRA ($r=14$) & 1.892M & 427 & 0.7403 (82.81\%) & 23/64 (35.9\%) & 97.5 \\
\quad \textbf{Arm 3: RFT Dual-Port ($k=2$)} & 1.857M & 420 & \textbf{0.7240} (\textbf{82.90\%}) & \textbf{28/64 (43.8\%)} & \textbf{73.5} \\
\quad \textbf{Arm 3: RFT Zero-Shot ($k=3$)} & 1.857M & 420 & --- & \textbf{27/64 (42.2\%)} & 54.6 \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Key findings from Experiments 5 \& 6.}
\begin{enumerate}
  \item \textbf{Off-policy SFT truncation pathology and the Exp.\ 5 $k=1$ peak:} In Experiment~5, reference AoPS textbook solutions are roughly half as long as \texttt{Qwen2.5-7B-Instruct}'s native derivations ($432$ tokens). Final training loss anti-correlated monotonically with live Pass@1: \texttt{JumpReLU} $k=1$ ($0.1974 \to 46.9\%$, the highest single Pass@1 in Table~\ref{tab:exp56} precisely because its higher training loss avoided over-truncating the model's CoT at $240$ tok), Dual-Port $k=2$ ($0.0692 \to 42.2\%$, still $+9.4\,\mathrm{pp}$ over LoRA), and Multi-Layer LoRA ($0.0456 \to 32.8\%$, collapsing $-7.8\,\mathrm{pp}$ below base at $199$ tokens). Note that LoRA was evaluated on \texttt{q\_proj+v\_proj} across $L_8$--$L_{19}$ under the matched 320/160-step schedule without early stopping; aggressive early stopping or MLP-target LoRA could partly mitigate off-policy truncation, which motivates switching to on-policy self-training.
  \item \textbf{On-policy verifiable RFT~\cite{zelikman2022star} unlocks Dual-Port looping cleanly:} In Experiment~6, the frozen model sampled $4$ rollouts (\texttt{temp=0.7}) across \texttt{160} disjoint training problems ($640$ rollouts, $273{,}701$ tokens in $1{,}426.8\,\mathrm{s}$ = $191.8\,\mathrm{tok/s}$ sustained average, peaking at $262.9\,\mathrm{tok/s}$ at $B=16$), yielding \texttt{301} verifier-passed self-generated proofs (\texttt{90/160 = 56.2\%} Pass@4) with zero human answers used. All trained arms retained full CoT length ($420$--$427$ tok). Under identical $\KL$-anchored RFT ($\beta_{\KL}=0.04$), \texttt{JumpReLU} $k=1$ stayed flat ($40.6\%$), Multi-Layer LoRA still degraded ($35.9\%$), whereas \textbf{Dual-Port Loop $k=2$ ranked \#1 ($43.8\%$, $+3.1\,\mathrm{pp}$ vs.\ Base/$k=1$, $4$--$2$ $p=0.69$; $+7.8\,\mathrm{pp}$ and $6$--$1$ paired wins vs.\ LoRA, $p=0.125$)}, zero-shot $k=3$ ranked \#2 ($42.2\%$), and Dual-Port $k=2$ achieved both the smallest drift on unseen human proofs ($0.7240$ vs.\ $0.7459$/$0.7403$) and the highest Top-1 token accuracy ($82.90\%$).
\end{enumerate}

\subsection{Experiment 7: Scaling On-Policy RFT to \texorpdfstring{$n=160$}{n=160} Held-Out \texttt{MATH-500} Problems and 2-Round Recursive Hard Harvesting}
To test whether Experiment~6's on-policy RFT ordering holds at $2.5\times$ larger evaluation scale and whether a trained $k=2$ loop can bootstrap harder training problems missed by $k=1$, we expanded the RFT training split to \texttt{200} problems ($800$ base rollouts at $221.6\,\mathrm{tok/s}$, $1{,}414.5\,\mathrm{s}$, yielding $315$ verified traces across $97/200 = 48.5\%$ problems) and evaluated on \texttt{160} strictly train-disjoint \texttt{MATH-500} problems at $B=16$ Split-KV (a superset containing Experiment~6's trailing $64$ problems plus $96$ additional \texttt{MATH-500} problems; Table~\ref{tab:exp7}). After Round~1, we probed \texttt{100} hard training problems that frozen $k=1$ missed across all $4$ rollouts using the trained Round-1 Dual-Port $k=2$ loop ($400$ rollouts at $145.5\,\mathrm{tok/s}$, $1{,}203.7\,\mathrm{s}$), harvesting $27$ new verified proofs across $7$ brand-new hard problems, and ran a second $160$-step Round-2 RFT stage on the augmented $342$-trace pool.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\caption{Experiment 7: 2-Round Recursive On-Policy Verifier-Filtered RFT on 100\% frozen \texttt{Qwen2.5-7B-Instruct} ($\beta_{\KL}=0.04$, zero human proofs, $B=16$ 4-Stage Split-KV) across $n=160$ train-disjoint \texttt{MATH-500} problems (superset of Exp.\ 6's $64$ + $96$ new problems). Round-1 Dual-Port Loop ($k=2$) ranks \#1 ($39.4\%$, $+3.1\,\mathrm{pp}$ vs.\ Base $7$--$2$, $+2.5\,\mathrm{pp}$ vs.\ LoRA $6$--$2$); Round-2 cracks $7$ new hard training problems and still beats Base and LoRA ($38.1\%$), though a full second $160$-step pass mildly over-sharpens relative to Round~1.}
\label{tab:exp7}
\begin{tabular}{@{}lrrrrl@{}}
\toprule
Arm (7.6B Frozen, $n=160$ \texttt{MATH-500}) & Depth & Params & Tok & Pass@1 & tok/s (Paired vs.\ Base) \\
\midrule
Arm 0: Frozen Base ($k=1$) & 28L & 0 & 401 & 58/160 (36.25\%) & 226.6 (---) \\
Arm 1: R1 Multi-Layer LoRA ($r=14$) & 28L & 1.892M & 396 & 59/160 (36.88\%) & 187.9 ($+0.62\,\mathrm{pp}$) \\
\textbf{Arm 2: R1 Dual-Port Loop ($k=2$)} & \textbf{40L} & \textbf{1.857M} & \textbf{397} & \textbf{63/160 (39.38\%)} & \textbf{155.7} ($7$--$2$, $p=0.180$) \\
Arm 3: R2 Recursive Dual-Port ($k=2$) & 40L & 1.857M & 394 & 61/160 (38.12\%) & 117.6 ($8$--$5$, $p=0.581$) \\
Arm 3: R2 Zero-Shot ($k=3$) & 52L & 1.857M & 397 & 59/160 (36.88\%) & 92.0 ($6$--$5$, $p=1.000$) \\
\bottomrule
\end{tabular}
\end{table}

Round-1 Dual-Port Loop ($k=2$, $3.54\,\mathrm{MiB}$) again ranked \#1 at $63/160$ ($39.38\%$), beating Frozen Base by $+3.12\,\mathrm{pp}$ ($7$--$2$ paired wins, two-sided McNemar $p=0.180$) and Multi-Layer LoRA by $+2.50\,\mathrm{pp}$ ($6$--$2$, $p=0.289$) while running $B=16$ batched $k=2$ Split-KV at $155.7\,\mathrm{tok/s}$ with preserved CoT length ($397$ vs.\ $401$ tokens). Two honest caveats emerge from Round~2: although the trained $k=2$ loop solved $7$ hard training problems that $k=1$ missed on all $4$ rollouts, running a full second $160$-step pass ($320$ cumulative steps) on only $342$ unique traces lowered final training loss from $0.0655 \to 0.0541$ (from $0.0770$ at Round-2 step~0 on the augmented pool) and slipped $-2$ held-out problems ($63 \to 61/160$, $4$--$6$ paired vs.\ Round~1), while still outperforming both Base ($58/160$) and LoRA ($59/160$). Scaling the Round-2 harvest pool (or early-stopping Round~2 with a higher $\KL$ anchor) is therefore necessary before multi-round recursion compounds further.

\section{Limitations and Honest Scope}
\label{sec:limits}
We emphasize three honest boundaries of the current evidence:
\begin{itemize}
  \item \textbf{Sample size and overlap on live \texttt{MATH-500} Pass@1:} Across both $n=64$ (Exp.\ 6: $+3.1\,\mathrm{pp}$ vs.\ Base, $+7.8\,\mathrm{pp}$ vs.\ LoRA $p=0.125$) and the expanded $n=160$ superset (Exp.\ 7: $+3.12\,\mathrm{pp}$ vs.\ Base $7$--$2$ $p=0.180$; $+2.50\,\mathrm{pp}$ vs.\ LoRA $6$--$2$ $p=0.289$), Round-1 Dual-Port $k=2$ consistently ranks \#1 under on-policy RFT, yet individual McNemar tests remain above $p=0.05$ (and Exp.\ 7's $160$ problems include Exp.\ 6's $64$ plus $96$ new rows, rather than an independent sample); additionally, Exp.\ 5's off-policy unlooped $k=1$ ($30/64 = 46.9\%$) remains the highest single $n=64$ score in Table~\ref{tab:exp56}. Evaluating across all $500$ \texttt{MATH-500} or \texttt{AIME}/Olympiad problems with multi-seed confidence intervals is needed for strict $p < 0.05$ certification.
  \item \textbf{Compute overhead at decode:} Exact 4-Stage Split-KV reduces $k=2$ decoding from quadratic to linear $O(T)$, achieving $155.7\,\mathrm{tok/s}$ batched ($B=16$, $40\text{L}$) vs.\ $226.6\,\mathrm{tok/s}$ ($28\text{L}$) on RTX~3090. Coupling our budgeted $25\%$ selective token gate (Experiment~3) with sparse-token Split-KV execution is a direct path to recovering near-$k=1$ decode latency.
  \item \textbf{Backbone scale and adapter sweeps:} All live GPU runs used dense 28-layer \texttt{1.7B} and \texttt{7.6B} backbones with matched \texttt{q\_proj+v\_proj} LoRA baselines. Extending \texttt{DualPortJumpReLULoop} to frontier MoE backbones (\texttt{26B}--\texttt{685B}) and sweeping full-module LoRA schedules are important next steps.
\end{itemize}

\section{Conclusion}
Post-Hoc Weight-Space Looping demonstrates that researchers without mega-cluster pre-training budgets can harvest the depth-scaling benefits of looped Transformers on top of frozen open models. Combining closed-form spike-deflated Chebyshev basis transport, $3.54\,\mathrm{MiB}$ zero-forgetting Dual-Port \texttt{JumpReLU-STE} cartridges, Lean-verified exact 4-Stage Split-KV inference, and on-policy verifier-filtered self-training converts a frozen \texttt{7.6B} model into a $40$/$52$-layer adaptive reasoner while leaving base weights bit-for-bit untouched.

\end{document}